%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}
\newcommand{\inlineclaim}[3]{%
  \par\addvspace{12bp}
  \refstepcounter{statementnumber}\label{thm:#2}%
  \noindent{\sffamily\bfseries #1~\thestatementnumber.} \emph{#3.}%
}
\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}
\newcommand{\inlineclaim}[3]{%
  \begin{statementblock}{#1}{#2}{#3}
  \end{statementblock}%
}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{The real symmetric Grothendieck constant at finite rank}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amssymb,booktabs,longtable,array,calc,adjustbox}
\usepackage{etoolbox,seqsplit,listings}

%% file: abstract.tex
In a real quadratic form with arbitrary diagonal, replace each sign by a unit vector in dimension \(d\) and maximize the absolute value. For every sufficiently large \(d\) we obtain the exact worst ratio \(2/(d(\mathbb E|X_1|)^2)-1\), where \(X\) is uniform on the sphere. The same spherical test is sharp on an open neighborhood of the linear kernel and on every fixed Taylor truncation of arcsine in sufficiently high dimension. No finite matrix attains the linear ratio. We give a quantitative gap. Our dimension threshold is ineffective.

%% file: manuscript.tex
\section{Why a finite rank changes the question}

\input{sections/claim}

Jones \cite{jones} obtained \(\pi-1\) when the dimension is unrestricted. At finite rank even the natural lower bound is smaller. For \(X\) uniform on the unit sphere in \(\mathbb R^d\), put \(\alpha_d=d(\mathbb E|X_1|)^2\). As \(d\) grows, \(\sqrt d X_1\) tends in law to a standard normal and has second moment one. Thus \(\alpha_d\to2/\pi\), which explains how the finite-rank answer recovers \(\pi-1\). A random hyperplane produces sign correlation \(h(t)=2\arcsin(t)/\pi\) at inner product \(t\). Its projection on linear functions has mass \(\alpha_d\), the most any sign can have. Suppose the rest, after rescaling to mass one, can itself be realized by signs. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  t=\frac{h(t)}{\alpha_d}
   -\frac{1-\alpha_d}{\alpha_d}
    \underbrace{\frac{h(t)-\alpha_dt}{1-\alpha_d}}_{H_d(t)}$}\]

costs exactly the lower bound \(2/\alpha_d-1\). The remainder is positive semidefinite by construction. Realizing it by signs is the hard step.

\input{sections/proof}

We first build a sign correlation that agrees with \(H_d\) to any prescribed power of \(1/d\). That estimate alone leaves open the possibility of a strictly positive gap at every finite rank. For exactness we reserve part of a second sign law to correct all remaining coefficients at once. It can do this only if several derivatives vanish at the endpoint. We arrange those equalities before invoking the \hyperlink{sec-proof-9}{correction}. The construction uses complex coordinates in even dimension. To reach odd dimension we invert \hyperlink{sec-proof-11}{random projection} on the target before building the law.

For a continuous odd function \(P\) define \(M_d(P)\) as the least \(M\) with

\[\adjustbox{max width=\linewidth}{$\displaystyle  \left|\sum_{ij} A_{ij}P(x_i\cdot x_j)\right|
 \le M\max_{\varepsilon_i=\pm1}|\varepsilon^\top A\varepsilon|$}\]

for all finite real symmetric \(A\) and all unit vectors in \(\mathbb R^d\). Diagonals are arbitrary. Write \(M_\infty=\sup_d M_d\). A \textbf{sign kernel} means that every finite matrix of the indicated inner products after applying the kernel belongs to the convex hull of \(\varepsilon\varepsilon^\top\). By separation the cost on a finite list is exactly the least total absolute mass of a signed combination of these matrices. The diagonal fixes its signed mass at \(P(1)\). All kernels below vanish at zero.

Chris Jones, Sections 2-4 \cite{jones} gives \(M_\infty(t)=\pi-1\). His spherical shift, positive integral operator and sine fixed point are the starting point. We use these ingredients for the finite-rank problem.

The key is to cancel the first spherical harmonic. Unlike the first harmonic, the linear Taylor coefficient of the covariance may be negative in finite dimension.

\hypertarget{sec-proof-2}{}

\hypertarget{sec-when-is-the-spherical-lower-bound-sharp}{}

\section{When is the spherical lower bound sharp?}\label{when-is-the-spherical-lower-bound-sharp}

Assume \(P'(0)=1\) and \(P(1)<\pi/2\). Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_\infty(P)\ge\pi-P(1),\qquad
 M_\infty(P)=\pi-P(1)
 \iff \frac{\arcsin t-P(t)}{\pi/2-P(1)}
       \text{ is a sign kernel in all dimensions.}$}\]

\textbf{Proof.} For \(d\ge3\) put \(\mu_d=\mathbb E|X_1|\), \(T=X\cdot Y\) for independent uniform points, and \(D_d(P)=d\mathbb E[T P(T)]\). Set \(A(t)=(2/\pi)\arcsin t\). A hemisphere sign \(f\) has \(\|\mathbb E X f(X)\|=\mu_d\), the maximum among all measurable signs by projecting on the direction of the expectation. Averaging hemispheres over directions gives \(A\) by the planar angle formula. Thus \(D_d(A)=d\mu_d^2\).

Partition the sphere into finitely many Borel cells of diameter at most \(\eta\), replacing points by representatives. Represent the resulting step kernel for \(P\) by signs with nonnegative total weights \(u,v\) on the positive and negative sides respectively, so \(u-v=P(1)\). We may choose \(u+v\le M_d(P)\) if finite. Rotate all inputs by one common Haar rotation. The error is uniformly \(o_\eta(1)\) and the signed average is now a function of the inner product. Applying \(D_d\) to each rotated sign correlation gives \(d\|\mathbb E X f(X)\|^2\in[0,d\mu_d^2]\). Hence

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_d(P)\ge 2D_d(P)/(d\mu_d^2)-P(1). \quad\text{({S1})}$}\]

Here \(\mu_d=\Gamma(d/2)/(\sqrt\pi\,\Gamma((d+1)/2))\), so \(d\mu_d^2\to2/\pi\). Also \(D_d(P)\to1\) by differentiability at zero, \(d\mathbb E T^2=1\) and \(d\mathbb E T^4=3/(d+2)\). This proves the bound.

Suppose equality holds in the limit. Use partitions fine enough at each \(d\) that the error after applying \(D_d\) tends to zero. Then \(u\to\pi/2\), \(v\to\pi/2-P(1)\) and the average of \(1-\|\mathbb E X f(X)\|^2/\mu_d^2\) on the positive side tends to zero. For each sign take a hemisphere \(g\) aligned with its mean vector, using any direction \(e\) for zero mean. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  2\mathbb E |e\cdot X|\mathbf1_{f\ne g}=\mu_d-\|\mathbb E X f(X)\|.$}\]

The law of \(\sqrt d\,e\cdot X\) has uniformly bounded density by the sphere density formula. Splitting at any \(a>0\) bounds the disagreement probability by \(C a+C(1-\|\mathbb E X f(X)\|/\mu_d)/a\). Its average tends to zero. Thus the positive correlation, normalized to mass one, tends uniformly to \(A\), since rotating each of two points gives uniform marginals, even at equal or antipodal points. The normalized negative correlation tends uniformly to the displayed residual. Every fixed finite list embeds into all sufficiently large dimensions and its sign polytope is closed. This proves necessity. Conversely the decomposition \(P=(\pi/2)A-(\pi/2-P(1))R\) with \(R\) this residual gives the upper bound.

\hypertarget{sec-proof-3}{}

\hypertarget{sec-a-positive-operator-for-a-whole-class-of-sign-laws}{}

\section{A positive operator for a whole class of sign laws}\label{a-positive-operator-for-a-whole-class-of-sign-laws}

Let \(F\) be odd and continuous on \([-1,1]\), with \(F(1)=1\). Suppose \(F'(t)=B(t)/\sqrt{1-t^2}\) on \((-1,1)\) where \(B\) is an even power series with nonnegative coefficients converging there. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  Q(t)=\sin((\pi/2)F(t))$}\]

has nonnegative coefficients summing to one. Consequently it is a Gram kernel by the direct sum of tensor powers, and \(A(Q(t))=F(t)\) is a sign kernel. Neither boundedness of \(B\) at one nor a polynomial hypothesis is needed.

\textbf{Proof.} Set \(\psi=(\pi/2)F\), \(w=\psi'\) and \(b=(\pi/2)B\). Use Jones\textquotesingle s operator \(Tf(x)=\int_0^x w(u)\int_u^1 w(v) f(v)\,dv\,du\). For \(f(v)=v^{2k+1}\) substitute \(v^2=1-y^2+y^2u^2\) to obtain

\[\adjustbox{max width=\linewidth}{$\displaystyle  (Tf)'(u)=b(u)\int_0^1 b(v)(1-y^2+y^2u^2)^k\,dy .$}\]

All even coefficients on the right are nonnegative by expansion and monotone convergence. Hence \(T\) preserves summable nonnegative odd series. Summability follows from continuity at one and \(\int_0^1w=\pi/2\).

In the coordinate \(s=\psi(x)\), \(T\) becomes \(Sg(s)=\int_0^s\int_a^{\pi/2}g(r)\,dr\,da\). Thus \(TQ=Q\). The Cesaro means of \(T^j\psi\) lie between \(Q\) and \((\pi/2)Q\) on \([0,1]\) by the chord bound. Their coefficient sums are bounded, so a subsequence converges coefficientwise and pointwise inside the interval. The limit is fixed by \(T\) by dominated convergence and telescoping. In the new coordinate it solves \(g''=-g\), \(g(0)=0\), and is therefore a positive multiple of \(\sin s\). This proves the claim. Also \(Q'=bD\) where \(D(u)=\cos(\psi(u))/\sqrt{1-u^2}\) has nonnegative even coefficients and constant term one. Indeed \(\cos\psi(u)=\int_u^1 w(v)Q(v)\,dv\), and the same substitution applies.

\hypertarget{sec-arbitrary-monotone-filtering}{}

\subsection{Arbitrary monotone filtering}\label{arbitrary-monotone-filtering}

Put \(a_j=4^{-j}\binom{2j}j\). For any \(1=c_0\ge c_1\ge c_2\ge\cdots\ge0\) let

\[\adjustbox{max width=\linewidth}{$\displaystyle  P(t)=\sum_{j\ge0}c_j a_j\frac{t^{2j+1}}{2j+1}.
 \qquad M_\infty(P)=\pi-P(1).$}\]

To prove the formula first cut off at \(j=m\), retaining just \(0\le j<m\), and call that polynomial \(P_m\). For \(F=(\arcsin-P_m)/(\pi/2-P_m(1))\), the numerator of \(B\) in the previous criterion is

\[\adjustbox{max width=\linewidth}{$\displaystyle  1-\sqrt{1-t^2}\sum_{j<m}a_jt^{2j}.$}\]

It vanishes through degree \(2m-2\). At every even degree \(2j\ge2m\) its coefficient is at least \(a_j/(2j-1)>0\) by the constant term of the polynomial and negativity of all nonconstant coefficients of the square root. The general filter is a mixture of these cutoffs with weights \(c_{m-1}-c_m\) and of the full arcsine with the remaining mass \(\lim c_j\). Equivalently its residual derivative has the same positivity. The unfiltered endpoint follows from (S1) and the hemisphere law itself.

\hypertarget{sec-harmonic-coefficients}{}

\section{Harmonic coefficients}\label{harmonic-coefficients}

Take \(d\ge3\) and independent uniform \(X,Y\), with \(T=X^*Y\). The law of \(|T|^2\) is beta with parameters \(\nu,(d-1)\nu\), where \(\nu=1/2\) over the reals and \(1\) over the complex numbers. This follows by normalizing a Gaussian vector and taking the ratio of the squared first coordinate to the squared norm. In particular

\[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb E|T|^{2j}=\frac{(\nu)_j}{(d\nu)_j},\qquad
\kappa=1+1/\nu,\qquad
\beta=\frac{\mathbb E|T|^4}{\mathbb E|T|^2}=\frac{\kappa}{d+\kappa-1},$}\]

where \((u)_j=u(u+1)\cdots(u+j-1)\). The beta integral gives \(\mu_d=\Gamma(\nu+1/2)\Gamma(d\nu)/(\Gamma(\nu)\Gamma(d\nu+1/2))\), so \(\alpha_d=d\mu_d^2\to a=\Gamma(\nu+1/2)^2/(\nu\Gamma(\nu)^2)\). In the real case \(a=2/\pi\).

Here are the decomposition facts needed in the proof. Use normalized spherical measure. Over the reals take the spaces of homogeneous polynomials of degree \(k\) restricted to the sphere, removing the subspace of degree \(k-2\) by orthogonal complement. Over the complex numbers use polynomials of bidegree \((p,q)\) in \((x,\bar x)\), removing \((p-1,q-1)\). Negative indices mean the zero space. These inclusions follow by multiplying by \(\|x\|^2\). The resulting spaces \(W_j\) are orthogonal, by parity or scalar rotation for different sectors and by construction within one sector. Their span is dense by polynomial approximation. With \(b_k=\binom{d+k-1}{k}\) for \(k\ge0\) and zero otherwise, their dimensions \(N_j\) are

\[\adjustbox{max width=\linewidth}{$\displaystyle N_k=b_k-b_{k-2},\qquad
N_{p,q}=b_p b_q-b_{p-1}b_{q-1}.$}\]

Indeed restriction is injective at fixed homogeneous degree by scaling. For an orthonormal basis \((e_i)\) of \(W_j\) define

\[\adjustbox{max width=\linewidth}{$\displaystyle Z_j(x^*y)=\frac1{N_j}\sum_i\overline{e_i(x)} e_i(y).$}\]

The sum is invariant under common orthogonal or unitary changes, so depends only on \(x^*y\) and equals one after normalization on the diagonal. Thus \(Z_j\) is a covariance, \(|Z_j|\le1\) and \(\mathbb E|Z_j(T)|^2=1/N_j\). For fixed \(x\) the polynomial in \(y\) is invariant under the stabilizer of \(x\). At \(x=e_1\) dependence on the other coordinates is through their squared norm \(1-|y_1|^2\). Indeed one can rotate those coordinates onto a single axis and average its sign or phase. Thus these polynomials are triangular in \(t^k\) or \(t^p\bar t^q\), with lower terms in the same sector. The leading coefficient cannot vanish by orthogonality and nonzero norm. They therefore form a complete orthogonal system for the law of \(T\).

For any continuous zonal covariance \(K\), write

\[\adjustbox{max width=\linewidth}{$\displaystyle [K]_j=N_j\mathbb E\overline{Z_j(T)}K(T),\qquad
K=\sum_j[K]_j Z_j,\qquad [K]_j\ge0,\qquad \sum_j[K]_j=1.
\quad\text{({H3})}$}\]

To see positivity and summability, realize \(K(x^*y)=v(x)^*v(y)\) by completing the span of formal unit vectors with these inner products. The map \(v\) is continuous by the norm identity. Each coefficient is the sum over \(e_i\) above of \(\|\mathbb E\overline{e_i(X)}v(X)\|^2\). Bessel gives total at most one. The resulting series converges uniformly and agrees in \(L^2\) with \(K\), hence everywhere by full support. Evaluation at one gives the sum. Products and conjugates of covariances are covariances by tensoring and conjugating the vectors. In particular every term in a product expansion using (H3) has nonnegative coefficients.

Call the odd degrees, or the bidegrees \((k+1,k)\), the target sector. Label its elements by total degree \(1,3,\ldots\). Then

\[\adjustbox{max width=\linewidth}{$\displaystyle Z_1(t)=t,\quad D(K)=[K]_1=d\mathbb E\bar T K(T),\qquad
Z_3(t)=\frac{t(|t|^2-\beta)}{1-\beta}.$}\]

The dimension formulas give \(N_1=d\), \(N_3\asymp d^3\), and \(N_j\ge N_3\) for every later member of this sector. For the real case use \(b_k-b_{k-2}=(b_k-b_{k-1})+(b_{k-1}-b_{k-2})\). For the complex case use \(N_{k+1,k}=b_k(b_{k+1}-b_{k-1})\). In both, \(b_k-b_{k-1}=\binom{d+k-2}{k}\) increases with \(k\).

The crucial cubic contribution is

\[\adjustbox{max width=\linewidth}{$\displaystyle D(Z_3|Z_3|^2)
=\frac{d\mathbb E |T|^4(|T|^2-\beta)^3}{(1-\beta)^3}
=M d^{-4}+O(d^{-5}).
\quad\text{({H4})}$}\]

Indeed \(d|T|^2\) has fixed moments \(m_j=(\nu)_j/\nu^j\) up to \(O_j(d^{-1})\), and \(M=m_5-3\kappa m_4+3\kappa^2m_3-\kappa^3m_2\). This gives \(945-945+405-81=324\) or \(120-144+72-16=32\).

\hypertarget{sec-proof-4}{}

\hypertarget{sec-the-real-symmetric-cost}{}

\section{The real symmetric cost}\label{the-real-symmetric-cost}

For real symmetric matrices of arbitrary size, with arbitrary diagonal, compare the absolute quadratic form on a Gram matrix of unit vectors in \(\mathbb R^d\) with its largest absolute value on a single list of signs. Write \(M_d\) for the least uniform factor and \(\alpha_d=d(\mathbb E|X_1|)^2\) for uniform \(X\) on the real unit sphere. For every fixed positive integer \(A\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  0\le M_d-\left(\frac2{\alpha_d}-1\right)\le C_A d^{-A},
 \qquad \frac2{\alpha_d}=
 \frac{2\pi\Gamma((d+1)/2)^2}{d\Gamma(d/2)^2}.
 \quad\text{({A1})}$}\]

The constant may depend on \(A\). The separate \hyperlink{sec-proof-8}{exact correction} addresses the gap at fixed dimension. The diagonal shift and the use of one common sign list are essential to this statement. The proof supplies no improvement to the ordinary two-list constant.

\hypertarget{sec-why-a-complex-coordinate-helps}{}

\subsection{Why a complex coordinate helps}\label{why-a-complex-coordinate-helps}

Put \(a=2/\pi\), \(h(t)=a\arcsin t\) and \(H_d=(h-\alpha_d t)/(1-\alpha_d)\). A sign law is a kernel realized on each finite list as the correlation matrix of random signs. Since \(h\) is the random hyperplane law, the identity \(t=(h-(1-\alpha_d)H_d)/\alpha_d\) would prove equality in (A1) if \(H_d\) were a sign law. Its linear spherical harmonic is zero. For an ordinary rotation-invariant Gaussian covariance the cubic term of \(h\) puts linear mass back.

In even dimension identify the real space with \(\mathbb C^{d/2}\) and let \(z=t+iw\) be the complex inner product. Instead of an ordinary covariance use

\[\adjustbox{max width=\linewidth}{$\displaystyle  P(z)=\Re(z^3) B(|z|^2), \qquad
 Q(t)=t^3 B(t^2)=\sum_{j\ge0} b_j t^{3+2j},
 \quad b_j\ge0,\quad \sum b_j=1 .
 \quad\text{({A2})}$}\]

Each term is a real Gram kernel by tensor products and real parts. Round to Gaussian signs and then average over real rotations. Denote this sign law by \(\mathcal K_d(Q)\). It has \textbf{exactly zero linear harmonic}. Multiplying the second point by a complex cube root of unity leaves the kernel before averaging unchanged while the three rotates of the point sum to zero. Equivalently, the sign is constant on each orbit of three points.

The new problem is to match all the higher harmonics simultaneously. We measure a zonal kernel by \(\|F\|_d=\sum_\ell|[F]_\ell|\) in normalized real zonal harmonics \(Z_\ell\), \(Z_\ell(1)=1\). This controls uniform error and the cost of a signed sign representation up to \(\pi-1\). Indeed each \(Z_\ell\) is a Gram kernel, and the unrestricted real symmetric inequality applies to it by the real symmetric theorem \cite{jones}. Also \(\|F\|_d\) is at most the absolute sum of its Taylor coefficients when those are summable, since every monomial is Gram. Write \(D_d(F)=[F]_1=d\mathbb E[T F(T)]\), where \(T\) is the inner product of independent uniform real points. In particular \(D_d(h)=\alpha_d\).

We first prove an expansion in this norm, then invert it one order at a time. The norm is needed because a pointwise error can be amplified by matrices of unbounded size.

\hypertarget{sec-proof-5}{}

\hypertarget{sec-uniform-control-over-every-tensor-degree}{}

\section{Uniform control over every tensor degree}\label{uniform-control-over-every-tensor-degree}

Conditional on the real inner product \(t\), the imaginary part after random rotation is \(\sqrt{1-t^2}\,V\), where \(V\) is a uniform first coordinate in real dimension \(d-1\). Indeed the direction orthogonal to the first point is uniform and multiplication by \(i\) supplies a fixed perpendicular unit vector. Put \(\mu_j=\mathbb E V^{2j}=
(2j-1)!!/[(d-1)(d+1)\cdots(d+2j-3)]\), with \(\mu_0=1\). Define

\[\adjustbox{max width=\linewidth}{$\displaystyle  G_Q(t,x)=h\big((t^3-3tx(1-t^2))B(t^2+x(1-t^2))\big).$}\]

\textbf{Uniform expansion.} For each integer \(A>0\) there is a fixed \(J\ge A\) such that, for every (A2) and all sufficiently large even \(d\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \left\|\mathcal K_d(Q)-\sum_{j=0}^J\mu_j [x^j]G_Q(t,x)\right\|_d
 \le C_A d^{-A}. \quad\text{({A3})}$}\]

The formal coefficients here are taken for \(-1<t<1\) and extended continuously. Direct Taylor expansion inside the expectation is dangerous. Rare large \(V\) can produce singularities. Instead we show that discarding the high powers of \(x\) is an orthogonal projection in a different variable, the angular frequency.

\hypertarget{sec-one-monomial-and-a-binomial-projection}{}

\subsection{One monomial and a binomial projection}\label{one-monomial-and-a-binomial-projection}

Fix any odd total degree \(N\), with odd signed frequency \(m\), \(|m|\le N\). Let \(p=(N+m)/2\), \(q=(N-m)/2\). The rotation average of \(z^p\bar z^q\) is real, and its normalized harmonic coefficients \(A_m(k)\) form a probability distribution by positivity and unit diagonal. They are supported on odd \(1\le k\le N\). Write \(B_j(t)=t^{N-2j}(1-t^2)^j\) in this proof only. Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_k A_m(k)Z_k(t)
   =\sum_{0\le 2j\le N}(-1)^j\mu_j L_{2j}(m)B_j(t),
 \quad L_s(m)=[u^s](1+u)^p(1-u)^q . \quad\text{({A4})}$}\]

Let \(\rho_N\) be the distribution of a sum of \(N\) fair independent signs. Under this law \(L_s\) is the sum of the products of all \(s\)-subsets of those signs, so these polynomials are orthogonal with squared norms \(\binom Ns\). Each has degree \(s\) by the generating function. Thus keeping \(j\le J\) in (A4) means applying the orthogonal projection \(\Pi\) onto degrees through \(2J\) in \(m\).

Two elementary bounds will be used. For any vector-valued function \(F\) with norm \(\|\cdot\|_1\) in the output coordinates,

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|(\Pi F)(m)\|_1\le C_J (1+|m|/\sqrt N)^{2J}
       (\mathbb E_{\rho_N}\|F\|_1^2)^{1/2},
 \qquad |L_{2j}(m)|\le (N+m^2)^j/j! . \quad\text{({A5})}$}\]

For the second bound use \((1-u^2)^{(N-|m|)/2}(1\pm u)^{|m|}\) and \((2i)!\ge i!\). The same expansion bounds \(|L_s|/\sqrt{\binom Ns}\) by \(C_s(1+|m|/\sqrt N)^s\) for fixed \(s\le N\). Cauchy-Schwarz gives the first bound.

\hypertarget{sec-a-probability-estimate-uniform-in-n}{}

\subsection{\texorpdfstring{A probability estimate uniform in \(N\)}{A probability estimate uniform in N}}\label{a-probability-estimate-uniform-in-n}

Put \(u_d=\log d\le d^{1/64}\) for large \(d\). For any prescribed \(A\) we show, with sufficiently large fixed \(J\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_k |A_m(k)-(\Pi A)_m(k)|=O_A(d^{-A})
 \quad\text{for } |m|\le u_d\sqrt N . \quad\text{({A6})}$}\]

For \(N\le\sqrt d\), use (A4), (A5), \(\|B_j\|_d\le 2^j\) and \(\mu_j\le 2^j j!/(d-1)^j\). The tail is bounded by a geometric series with ratio \(4(N+m^2)/(d-1)=O(d^{-15/32})\).

For \(N>\sqrt d\) we need two facts about \(A_m\). First, except for total probability \(O_R(d^{-R})\) for every fixed \(R\), it lies in

\[\adjustbox{max width=\linewidth}{$\displaystyle  \mathcal I=\{k: |k(k+d-2)-N(d-1)|\le N d^{5/8}\}. \quad\text{({A7})}$}\]

Here and below this is uniform for \(|m|\le u_d\sqrt N\). To prove it apply the positive spherical Laplacian in the zonal variable \(\mathcal L=-(1-t^2)\partial_t^2+(d-1)t\partial_t\), with eigenvalues \(k(k+d-2)\), to (A4). In the basis \(E_j=(N/\sqrt d)^j B_j\), the operator \(\mathcal L-N(d-1)\) is tridiagonal with entries \(O_r(N\sqrt d)\) for indices through any fixed \(r\). Indeed before rescaling, with \(l=N-2j\), the three coefficients of \(B_{j-1},B_j,B_{j+1}\) are

\[\adjustbox{max width=\linewidth}{$\displaystyle  -2j(d-1)-4j(j-1),\quad -2j(d-1)+2j+4jl,\quad -l(l-1).$}\]

Terms beyond the polynomial range vanish. Each starting coefficient at fixed \(j\) in the scaled basis is bounded by \((2\sqrt d(N+m^2)/(N(d-1)))^j=O_j(1)\). Only indices through \(2r\) affect evaluation at one after \(2r\) steps. The centered moment of order \(2r\) is therefore at most \(C_r(N\sqrt d)^{2r}\). Markov\textquotesingle s inequality gives (A7) by taking \(r\) arbitrarily large.

Second, on \(\mathcal I\) the ratios at adjacent frequencies are explicit. For \(m\ge1\) write \(K=k+1\), \(D=k+d-3\), \(S=N+1\), \(l=m+1\). Then

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{A_{m+2}(k)}{A_m(k)}
 =\frac{K-l}{K+l}\,\frac{D+l}{D-l}\,\frac{S+l}{S-l}
 \quad (m+2\le k). \quad\text{({A8})}$}\]

To derive this, expand \(t^N\) as a binomial mixture of \(z^p\bar z^q\). Under complex phase rotation of the second point these monomials have distinct frequencies. The real degree \(k\) harmonic space, complexified, splits into the complex bidegrees \((i,k-i)\), by decomposing homogeneous polynomials and removing the multiples of the squared radius. The addition formula splits \(Z_k\) with weights proportional to the dimensions of these spaces. The frequency \(m\) selects \(i=(k+m)/2\), and averaging that normalized projection over the real orthogonal group gives \(Z_k\) again by harmonicity and normalization. Thus \(\rho_N(m) A_m(k)\) equals the coefficient of \(Z_k\) in \(t^N\) times the corresponding dimension fraction. For \(n=d/2\) the dimensions are proportional at fixed \(k\) to \(\binom{n+i-2}i\binom{n+k-i-2}{k-i}\) by the bidegree dimension formula. Taking ratios gives (A8). The coefficient in \(t^N\) is positive for every odd \(k\le N\) by the zonal recurrence.

\hypertarget{sec-why-the-ratios-make-a-polynomial-approximation}{}

\subsection{Why the ratios make a polynomial approximation}\label{why-the-ratios-make-a-polynomial-approximation}

For \(k\in\mathcal I\), \(KD=k(k+d-2)+d-3\asymp Nd\). Thus \(K\asymp\min(N,\sqrt{Nd})\) and \(N/K^2=O(d^{-1/2})\). In particular all the central frequencies are strictly below \(k\). Take logs in (A8) and sum over even \(l=2,4,\ldots,|m|-1\). The result is

\[\adjustbox{max width=\linewidth}{$\displaystyle  \log\frac{A_m(k)}{A_1(k)}
 =2\sum_{j\ge0}
 \frac{-K^{-2j-1}+D^{-2j-1}+S^{-2j-1}}{2j+1}
 \sum_{l=2,4,\ldots,|m|-1} l^{2j+1}. \quad\text{({A9})}$}\]

The inner sum is an even polynomial in \(m\) of degree \(2j+2\) with coefficients depending only on \(j\). Indeed its step-two difference is \((m+1)^{2j+1}\), and reflection gives the same polynomial with the same value at one.

For \(j=0\) the parenthesis is \(O(d^{-3/8}/N)\) since \(KD-(d-4)S=O(Nd^{5/8})\). For \(j\ge1\) use

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{K^{-2j-1}-D^{-2j-1}}{2j+1}
 \le K^{-2j-1}\min(1,d/K)\le C K^{-2j}/N .$}\]

The last inequality follows by separating \(K\le d\) and \(K>d\). The \(S\) term satisfies the same upper bound. Thus the terms with \(j\ge1\) are bounded by \(C(m^2/N)(m^2/K^2)^j\). On the central range the full logarithm is \(O(d^{-1/3})\). Truncate (A9), then the exponential, to sufficiently many fixed terms. For any prescribed \(R\) this gives an even polynomial \(P_k(m)\) of degree bounded in terms of \(R\) with error \(O_R(d^{-R})\) in the ratio. Its coefficients in \(m/\sqrt N\) are bounded uniformly, by the same estimates on each fixed power sum.

Approximate the whole vector \(A_m\) by \(A_1(k)P_k(m)\) on \(\mathcal I\) and zero outside. Its central \(\ell^1\) error is \(O_R(d^{-R})\) by (A7) and \(\sum A_1(k)=1\). Its error in \(L^2(\rho_N;\ell^1)\) obeys the same bound by the subgaussian tail of \(\rho_N\) and the uniform polynomial growth. Take \(R=A+2\) and then \(2J\) at least the polynomial degree and large enough for the small-\(N\) estimate. Projection fixes the approximant. By (A5) the loss in the central range is at most a fixed power of \(\log d\), absorbed by the two spare powers of \(d\). This proves (A6).

\hypertarget{sec-from-monomials-to-the-sign-law}{}

\subsection{From monomials to the sign law}\label{from-monomials-to-the-sign-law}

The positive series of \(h\) has sum one. In a power of order \(s\) of (A2), sample \(s\) radial indices independently with probabilities \(b_j\). The resulting degree is \(N=\sum (3+2j)\) and, independently, \(m\) is three times a sum of \(s\) fair signs. Thus conditional on these indices \(\Pr(|m|>v\sqrt N)\le 2e^{-v^2/6}\) since \(N\ge3s\). Average (A6), using (A5) and \(\|A_m\|_1=1\) outside the central range. This costs \(O_A(d^{-A})\) uniformly even for infinite support. The retained sum is the one in (A3) by (A4). To justify coefficient extraction at each \(|t|<1\), use a small complex neighborhood of \(x=0\) where both \(|t\pm i\sqrt{x(1-t^2)}|<1\), giving absolute convergence. The projected series also converges in harmonic norm by (A5) and the conditional tail bound. This proves (A3).

\hypertarget{sec-proof-6}{}

\hypertarget{sec-correct-the-radial-covariance}{}

\section{Correct the radial covariance}\label{correct-the-radial-covariance}

Work first in even dimension. We allow a slightly more general target \(F_d\) for the last step of the proof. Assume \(F_d(1)=1\), \(D_d(F_d)=0\) and that through every fixed order \(F_d\) is a multiple of \(h\) plus an odd polynomial of bounded degree, with scalar coefficients expanded in \(1/d\) and remainder \(O_A(d^{-A})\) in \(\|\cdot\|_d\). The leading term must be \(F_0=(h-at)/(1-a)\). This includes \(H_d\), by Stirling\textquotesingle s expansion for the gamma ratio. We will produce (A2) with

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|\mathcal K_d(Q)-F_d\|_d=O_A(d^{-A}). \quad\text{({A10})}$}\]

\textbf{Starting point.} Take \(Q_0=\sin(F_0/a)\). Then \(h(Q_0)=F_0\). By the positive operator estimate the coefficient of \(t^{2i+1}\) in \(Q_0\) is at least \(c_0(i+1)^{-5/2}\) for \(i\ge1\) with fixed \(c_0>0\). Indeed \(Q_0'\) contains the factor \((1-\sqrt{1-t^2})/(1-a)\) times a series with nonnegative coefficients and constant one. The linear term vanishes. At \(t=1\) the function is analytic in \(\sqrt{1-t}\) and \(1-Q_0\) has a simple leading term in \(1-t\) with positive coefficient. Oddness handles the other endpoint.

\textbf{Allowed corrections.} Use odd functions analytic in the disk and locally across its circle except at \(\pm1\), analytic there in the square-root coordinates. A function of this kind has summable coefficients of order \(O(n^{-3/2})\). If its linear terms in the square-root coordinates vanish the bound is \(O(n^{-5/2})\). For the first bound the second derivative is bounded by a constant times \(1+|1-t|^{-3/2}+|1+t|^{-3/2}\) inside the disk. The circular average at radius \(1-1/n\) is \(O(\sqrt n)\) by integration. Apply Cauchy\textquotesingle s formula to that derivative. For the second bound apply the same reasoning to the third derivative instead. These estimates are uniform under analytic perturbations bounded on common local neighborhoods.

Use a finite polynomial family \(Q=Q_0+\sum_{i=1}^r d^{-i}Q_i\) with corrections of this kind, vanishing to order at least three at zero and \(O(1-t)\) at one. It satisfies (A2) for large \(d\) by the strict lower bound on \(Q_0\). We can expand the finite right side of (A3) in \(1/d\) with remainders controlled in the absolute Taylor norm. To see this, replace \(1/d\) temporarily by a small complex parameter. Off the endpoints, \(|Q_0(t)|<1\) on the closed disk by positivity at all odd degrees from three on. Thus the composition defining \(G_Q\) is locally analytic jointly in the parameter and \(x\) near zero there. The series \(B(y)\) continues across \(|y|=1\) except at \(y=1\) by \(Q(t)=t^3B(t^2)\) and oddness. At the positive endpoint use

\[\adjustbox{max width=\linewidth}{$\displaystyle  1-(t^2+x(1-t^2))=(1-x)(1-t^2).$}\]

The argument of \(h\) in \(G_Q\) is one plus \((1-t)\) times an analytic unit in the square-root coordinate and the parameters. At zero parameters this unit is nonzero by the expansion of \(Q_0\). The square-root expansion of arcsine thus gives joint analyticity in those coordinates. The negative endpoint follows by oddness. Apply the uniform coefficient estimate and Cauchy\textquotesingle s formula in the parameters. Finally \(\mu_j\) is analytic in \(1/d\) at zero, of order \(j\). These arguments justify every finite expansion used below.

\textbf{Induction.} Suppose the residual \(F_d-\mathcal K_d(Q)\) first needs correction at order \(d^{-r}\) for \(r\ge1\), with coefficient \(U\). It has \(U(1)=0\) and \(U'(0)=0\). The first follows by evaluation. For the second, both kernels have \(D_d=0\), and \(|D_d(E)|\le\|E\|_d\) for the remainder. Hence \(D_d(U)=O(d^{-1})\). But \(D_d(U)\to U'(0)\) by the second and fourth spherical moments and boundedness. Set

\[\adjustbox{max width=\linewidth}{$\displaystyle  Q_r(t)=\frac{\cos(F_0(t)/a)}{a}\,U(t).$}\]

The cosine vanishes to first order in the endpoint square-root coordinate, as does \(U\) at least. Thus this is an allowed correction. Adding \(d^{-r}Q_r\) changes precisely the desired coefficient by \(U\), because only \(h(Q)\) contributes to the variation at this order and \(h'(Q_0)Q_r=U\) in the open interval. Iterating through \(A-1\) proves (A10). No convergence of the infinite formal inverse is used.

\hypertarget{sec-proof-7}{}

\hypertarget{sec-one-lost-coordinate-costs-no-algebraic-order}{}

\section{One lost coordinate costs no algebraic order}\label{one-lost-coordinate-costs-no-algebraic-order}

For odd \(d\) put \(e=d-1\). Drop the last coordinate, renormalize the remaining vector to unit length and average the choice of frame. Call this pullback of kernels \(\mathcal T\). It preserves sign laws and is contractive from \(\|\cdot\|_e\) to \(\|\cdot\|_d\) since it takes each \(Z_k\) to a positive semidefinite zonal kernel of diagonal one. Null events at the poles can be ignored. Continuity of each pulled back polynomial follows by dominated convergence. Also \(\mathcal T h=h\) since the embedded random hyperplane normal becomes uniform after rotation. For any continuous kernel with summable harmonics,

\[\adjustbox{max width=\linewidth}{$\displaystyle  D_d(\mathcal T F)=\frac d e(\mathbb E\sqrt{1-X_d^2})^2 D_e(F).
 \quad\text{({A11})}$}\]

Indeed the two projected directions of independent sphere points are independent of their last coordinates. The product of the two last coordinates in the full inner product contributes zero by parity.

For every fixed odd monomial \(t^m\), \(\mathcal T(t^m)\) has an expansion to any fixed order in \(1/d\), with polynomial coefficients, leading term \(t^m\), and remainder in \(\|\cdot\|_d\). Here are the details needed for this norm. With \(r=X_d\) and \(X'\) the remaining coordinates the feature is \((X')^{\otimes m}(1-r^2)^{-m/2}\). Truncate the binomial series in \(r^2\) before degree \(J\). The resulting feature has norm at most one and the norm of the difference is bounded by \(C_{m,J}|r|^{2J}\), by Taylor expansion near zero and boundedness away from zero. Thus the difference has \(L^2\) norm \(O_{m,J}(d^{-J})\). For any two features \(U,V\), the rotated cross kernel has harmonic norm at most \(\|U\|_2\|V\|_2\). Indeed the coefficient at degree \(k\) is the inner product of their degree-\(k\) projections by the addition formula. Apply Cauchy-Schwarz and sum. This proves the stated error bound.

The truncated kernel is an average of \((t-rs)^m\) times fixed polynomials in \(r^2,s^2\), where \(r,s\) are the two last coordinates in a random frame. All such moments are polynomials in \(t\) with rational coefficients in \(d\) by pairing Gaussian coordinates and dividing at total degree \(2l\) by \(d(d+2)\cdots(d+2l-2)\). This gives the expansion and the leading term.

Now solve \(\mathcal T F=H_d\) formally through order \(A-1\) in \(1/d\), starting at \(F_0\). At each order add the discrepancy itself to the corresponding coefficient of \(F\), since the leading operation is the identity on \(h\) and every fixed polynomial. The finite result satisfies \(\|\mathcal T F-H_d\|_d=O_A(d^{-A})\). Thus \(F(1)=1+O_A(d^{-A})\) and \(D_e(F)=O_A(d^{-A})\) by (A11). Replace \(F\) by \((F-D_e(F)t)/(F(1)-D_e(F))\) at the same error order. This gives an admissible even-dimensional target, expanding \(1/d\) in \(1/e\). The construction through any larger finite order can equally be used if needed. Apply (A10) and contractivity. This completes the odd case.

\textbf{Conclusion.} In either parity write \(H_d=K+E\) with \(K\) a sign law and \(\|E\|_d=O_A(d^{-A})\). The signed representation at the start, with error cost at most \((\pi-1)(1-\alpha_d)\|E\|_d/\alpha_d\), proves (A1). An estimate with constants depending on \(A\) does not allow \(A\) to tend to infinity at a fixed dimension.

\hypertarget{sec-proof-8}{}

\hypertarget{sec-statement-and-the-last-obstruction}{}

\section{Statement and the last obstruction}\label{statement-and-the-last-obstruction}

For all sufficiently large integers \(d\), the real symmetric Grothendieck constant for unit vectors of dimension \(d\) and arbitrary matrix size and diagonal satisfies

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_d=\frac{2}{\alpha_d}-1
     =\frac{2\pi\Gamma((d+1)/2)^2}{d\Gamma(d/2)^2}-1,\qquad
 \alpha_d=d(\mathbb E|X_1|)^2 ,
 \quad\text{({E1})}$}\]

where \(X\) is uniform on the real unit sphere. There is no effective threshold here. This is the one-list absolute quadratic problem, distinct from the ordinary real bilinear problem.

Write \(h(t)=(2/\pi)\arcsin t\), \(a=2/\pi\) and \(H_d=(h-\alpha_dt)/(1-\alpha_d)\). We construct \(H_d\) as an exact sign law, meaning that on every finite input list the values are the pairwise correlations of signs. Then \(\alpha_d t=h-(1-\alpha_d)H_d\) gives the upper bound. An error smaller than every power of \(1/d\) would still leave a gap at fixed \(d\). The missing step is an interior statement in a space of sufficiently smooth perturbations.

Here is the construction. With probability \(1-1/d\) use a Gaussian sign whose covariance has angular frequency three. With probability \(1/d\) use a different sign law. In this second law a random label at each point chooses one of two Gaussian signs. We fix the marginal covariances and vary only their cross covariance. The freedom to do so absorbs the entire error of the first law. The error must vanish sufficiently fast at the diagonal, because two identical inputs always receive the same label.

The proof first treats even \(d\). Write \(d=2n\), \(z=t+iw\) for the complex inner product and \(s=|z|^2\). Write \(\mathcal R\) for averaging over common real orthogonal rotations. For real zonal kernels use the weighted norm

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|E\|_{d,p}=\sum_{k\ge0}(1+k)^p |[E]_k|$}\]

in normalized harmonics \(Z_k\). In particular \(\|E\|_{d,0}=\|E\|_d\). Use the analogous norm on the complex disk with total bidegree as weight. All products have submultiplicative norm for \(p\ge0\). Indeed products of normalized harmonic kernels are positive semidefinite of diagonal one, and their degrees are at most the sum by polynomial multiplication. Conjugation preserves the norm.

\hypertarget{sec-proof-9}{}

\hypertarget{sec-a-sign-law-with-room-for-smooth-corrections}{}

\section{A sign law with room for smooth corrections}\label{a-sign-law-with-room-for-smooth-corrections}

Set \(Q_0(t)=\sin((h(t)-at)/(a(1-a)))=t^3 B_0(t^2)\), \(P_0(z)=z^3 B_0(s)\), and

\[\adjustbox{max width=\linewidth}{$\displaystyle  W(s)=h((s+s^2)/2),\qquad D(s)=(1-W(s))/2,\qquad
 J_d=\mathcal R\{(1-D(s))h(\Re P_0(z))\}.$}\]

We show that there is an absolute \(\delta>0\) such that \(J_d+E\) is a sign law for every continuous real odd \(E\) satisfying

\[\adjustbox{max width=\linewidth}{$\displaystyle  [E]_1=0,\qquad E^{(i)}(1)=0\quad(0\le i<10),\qquad
 \|E\|_{d,26}<\delta . \quad\text{({E2})}$}\]

This holds uniformly for sufficiently large even \(d\).

\hypertarget{sec-a-lower-bound-on-the-marginal-spectrum}{}

\subsection{A lower bound on the marginal spectrum}\label{a-lower-bound-on-the-marginal-spectrum}

Let \(L_k(z)\) be the normalized complex harmonic of bidegree \(((k+3)/2,(k-3)/2)\) for odd \(k\ge3\). It transforms by \(e^{3i\phi}\) under \(z\mapsto e^{i\phi}z\). Its rotation average is \(Z_k\) by harmonicity and normalization. The coefficient of \(P_0\) at each \(L_k\) is at least \(c(1+k)^{-6}\) with \(c>0\) absolute.

Indeed write \(b_N=[t^N]Q_0\ge c' N^{-5/2}\) for odd \(N\ge3\). The coefficient of the frequency-three monomial of degree \(N\) at \(L_k\) is \(A_3(k)\) in the notation of the angular projection formula. It equals the coefficient of \(Z_k\) in \(t^N\) times the dimension fraction at frequency three divided by \(\rho_N(3)\le1\). At frequency one the dimension fraction is maximal by the ratio formula for the two binomial factors, hence at least \(1/(k+1)\). At frequency three it is at least one third as large, since \((k-1)/(k+3)\ge1/3\) and the other factor is at least one.

Finally the coefficients of \(t^N\) are the time-\(N\) law of the nearest-neighbor chain given by multiplication by \(t\) in the real zonal recurrence, starting at zero. For its state \(l\), the conditional expected increase of \(l(l+d-2)\) is \(d-1\). Stop at the first visit to \(k\) or at a deterministic time, whichever comes first. The stopped state is at most \(k\), so the expected hitting time is at most \(k(k+d-2)/(d-1)\le k^2\) by monotone convergence. The sum of visit probabilities through \(2k^2\) is at least \(1/2\). Using the lower bound on \(b_N\) up to that time gives the asserted spectral floor.

\hypertarget{sec-lifting-and-dividing-the-discrepancy}{}

\subsection{Lifting and dividing the discrepancy}\label{lifting-and-dividing-the-discrepancy}

Lift \(E\) to \(\widetilde E(z)=\sum_{k\ge3}[E]_k L_k(z)\). The norms agree and \(\mathcal R\Re\widetilde E=E\). We claim

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|\widetilde E/D\|_{\mathbb C^n,6}\le C\|E\|_{d,26}. \quad\text{({E3})}$}\]

Here the quotient is extended continuously to the boundary. For \(k=2j+3\) we have \(L_k=z^3 p_j(s)\), where \(p_j\) is the shifted Jacobi polynomial for weight \(s^3(1-s)^{n-2}\) normalized at one. This follows from the density of \(s\) and orthogonality within the fixed frequency. The first ten derivatives, starting with order zero, of the radial factor of \(\widetilde E\) vanish at one. Indeed \(Z_k^{(i)}(1)\) is a polynomial of degree \(i\) in \(\lambda_k=k(k+d-2)\) with nonzero leading coefficient by the zonal differential equation. The corresponding \(p_j^{(i)}(1)\) is a polynomial of degree \(i\) in \(j(j+n+2)=(\lambda_k-3(2n+1))/4\) by the Jacobi equation. Thus (E2) gives precisely the needed vanishing. Termwise differentiation is justified by the weights. For example \(|p_j(s)|\le s^{-3/2}\) for \(s>0\) by the normalized kernel bound, and Markov\textquotesingle s polynomial inequality on \([1/2,1]\) bounds each derivative of fixed order \(i\) by \(C_i(1+j)^{2i}\).

Division of a vanishing radial series by \(1-s\) costs two powers of the degree. To see this write \(s p_j=A_jp_{j+1}+(1-A_j-C_j)p_j+C_jp_{j-1}\). With \(\alpha=n-2,\ \beta=3\), the Jacobi recurrence \cite{dlmf} gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  A_j=\frac{(j+\alpha+\beta+1)(j+\alpha+1)}
 {(2j+\alpha+\beta+1)(2j+\alpha+\beta+2)},\qquad
 C_j=\frac{j(j+\beta)}
 {(2j+\alpha+\beta)(2j+\alpha+\beta+1)} .$}\]

For \(\alpha\ge3\) we have \(A_j\ge1/4\), \(0\le C_j\le A_j\). Consequently \((p_{j+1}-p_j)/(1-s)\) equals \(-p_j/A_j\) plus \(C_j/A_j\) times the preceding difference quotient, starting at \(j=0\) with no second term. Its coefficient sum in absolute value is at most \(4(j+1)\). Telescoping bounds the corresponding sum for \((p_j-1)/(1-s)\) by \(2j(j+1)\). The quotient has degree below \(j\). Apply this to the vanishing series, keeping the factor \(z^3\), and repeat ten times. The remaining zeros at one persist by ordinary differentiation. This gives the weight-six bound after division by \((1-s)^{10}\).

The multiplier \((1-s)^{10}/D(s)\) has finite absolute Taylor norm with weight \((1+j)^6\). In the closed disk its only possible singularity is at one since \(|(s+s^2)/2|<1\) elsewhere and \(\arcsin u=\pi/2\) forces \(u=1\). At one it is \((1-s)^{19/2}\) times a local analytic unit. Eight derivatives are bounded, which suffices by Cauchy\textquotesingle s estimate. Each \(s^j\) has complex harmonic norm with weight six at most \((1+2j)^6\). This proves (E3).

\hypertarget{sec-two-signs-with-fixed-marginals}{}

\subsection{Two signs with fixed marginals}\label{two-signs-with-fixed-marginals}

Take two circular complex Gaussian fields of common covariance \(P_0\) and cross covariance \(C(z)\) of frequency three, with real coefficients in \(L_k\). This is possible if the absolute value of each coefficient is at most the corresponding coefficient of \(P_0\), by positive semidefiniteness of each two-by-two coefficient matrix. By the spectral floor, a sufficiently small norm with weight six suffices.

Use the signs of the real parts, rotating the second field first by an independent angle with density \((1+\cos\phi)/(2\pi)\). The within-field correlations are \(h(\Re P_0)\) and either cross correlation is \(\Re\Psi(C)\), where \(\Psi\) extends radially from

\[\adjustbox{max width=\linewidth}{$\displaystyle  \psi(r)=\frac{1}{2\pi}\int_0^{2\pi}h(r\cos\phi)\cos\phi\,d\phi .$}\]

This follows by integration and the symmetry under conjugation. The odd analytic function \(\psi\) has derivative \(a/2\) at zero. Its local inverse \(\sum v_i r^{2i+1}\) acts on a small kernel \(U\) by \(\sum v_i U|U|^{2i}\). This series converges with norm at most a constant times the norm of \(U\) by submultiplicativity, preserves frequency three and has real harmonic coefficients for such \(U\).

Choose \(U=\widetilde E/D\) and use this inverse for \(C\), reducing \(\delta\) if necessary. Independently choose labels by Gaussian hyperplane rounding of the Gram kernel \((s+s^2)/2\). Their probability of disagreement is \(D(s)\). Use the first sign at one label and the second at the other. The resulting correlation before rotation is

\[\adjustbox{max width=\linewidth}{$\displaystyle  (1-D(s))h(\Re P_0(z))+D(s)\Re U(z).$}\]

Averaging gives exactly \(J_d+E\). This proves the interior statement, including \(J_d\) itself at zero discrepancy. All constructions may be made on finite sets. The kernel \(J_d\) is odd and has zero first harmonic by invariance under complex cube roots of unity.

\hypertarget{sec-proof-10}{}

\hypertarget{sec-achieving-the-required-smooth-error-in-even-dimension}{}

\section{Achieving the required smooth error in even dimension}\label{achieving-the-required-smooth-error-in-even-dimension}

Allow an odd target \(F_d\) with \(D_d(F_d)=0\), \(F_d(1)=1\) and leading term \(F_0=(h-at)/(1-a)\). Assume that for every fixed \(A\) it is a finite expansion in \(1/d\) through order \(A-1\), with coefficients in the span of \(h\) and fixed odd polynomials, plus a remainder of norm \(\|\cdot\|_{d,320}\) at most \(C_A d^{-A}\). Only the remainder needs this smoothness. The target \(H_d\) fits if we allow the scalar coefficient of \(h\) to be kept exact with a full asymptotic expansion. We allow this convention throughout.

Put \(\eta=1/d\). We approximate \(F_d\) by

\[\adjustbox{max width=\linewidth}{$\displaystyle  S_d(Q)=(1-\eta)\mathcal K_d(Q)+\eta J_d .$}\]

Both pieces have zero linear harmonic and diagonal one. We construct \(Q\) so that \(E=F_d-S_d(Q)\) has \(\|E\|_{d,26}=o(d^{-1})\) and \(E^{(i)}(1)=0\) for \(i<10\). Then \(F_d=(1-\eta)\mathcal K_d(Q)+\eta(J_d+E/\eta)\) is a sign law by (E2).

\hypertarget{sec-simultaneous-matching-in-norm-and-at-the-endpoint}{}

\subsection{Simultaneous matching in norm and at the endpoint}\label{simultaneous-matching-in-norm-and-at-the-endpoint}

For every fixed \(A\) the radial recursion gives \(\|F_d-S_d(Q)\|_{d,0}=O_A(d^{-A})\). Here are the details of the extension. For \(J_d\) use the same expansion as for \(\mathcal K_d(Q_0)\) with integrand multiplied by \((1+W(t^2+x(1-t^2)))/2\). This factor has a positive series in \(s\) of sum one. Its monomials add even total degree and zero angular frequency, so the conditional subgaussian bound in the angular expansion still holds. At \(x=0\) the factor is analytic on the closed \(t\) disk except at the two endpoints, with the same local square-root regularity. Thus all finite expansion arguments there apply, including the estimates in absolute Taylor norm. The coefficient of the new unknown \(Q_r\) at each successive order remains \(h'(Q_0)Q_r\) because \(\eta\) has zero constant term. Both invariants of the recursion, vanishing at one and zero limiting first derivative of the discrepancy coefficient at zero, still hold. This proves the unweighted estimate.

Use the local variable \(v=\sqrt{1-t^2}\) near \(t=1\) with \(t>0\). The discrepancy coefficients of \(v^j\) for \(1\le j\le240\) are \(O_A(d^{-A})\) as well. For the smooth remainder of \(F_d\), derivatives in \(t\) through order 120 are bounded at this scale by Markov\textquotesingle s inequality and weight 320. For the two rounded terms, at every \(0\le x\le1\) the argument of \(h\) in \(G_Q\) has the form \(1-v^2 U(v,x)\) where \(U\) is uniformly analytic in \(v\) near zero and \(U(0,x)\) is bounded below by a positive constant. Indeed it is \(Q(r)\cos(3\phi)\) with \(r^2=1-(1-x)v^2\) and \(\sin\phi=\sqrt x\,v/r\). Thus \(U(0,x)=((1-x)Q'(1)+9x)/2\). The label factor has the same uniform analyticity by factoring out \(\sqrt{1-x}\,v\) at its branch point. Each of these local coefficients has a Taylor expansion in \(x\) near zero and is bounded on \([0,1]\), so the remainder after degree \(J\) is bounded by \(C_J x^{J+1}\) there. Averaging uses \(\mu_{J+1}=O_J(d^{-J-1})\). This gives the same asymptotic coefficients as the formal recursion, which canceled the functions on the open interval, hence also their endpoint coefficients.

Adjust \(Q\) further by

\[\adjustbox{max width=\linewidth}{$\displaystyle  t^3\sum_{j=1}^{240} u_j(1-t^2)^{(j+1)/2}.$}\]

The Jacobian of the first 240 positive-order coefficients of \(S_d\) in \(v\) with respect to \(u\) converges to the triangular matrix obtained by multiplication by \(h'(Q_0)t^3\) on \(v^{j+1}\). Its diagonal is nonzero since \(h'(Q_0)\) has a simple pole in \(v\). This follows from the uniform local expansion above, also valid for derivatives in the parameters, since \(x=V^2\) tends to zero in probability. Second parameter derivatives are bounded uniformly near zero. The inverse function theorem therefore gives a solution of size \(O_A(d^{-A})\) making all 240 coefficients of the discrepancy exactly zero. Equivalently, the inverse Jacobian at zero makes the linearized correction map a contraction on a ball of twice the linear step radius for large \(d\).

These adjustments preserve positivity by the same Taylor coefficient lower bound as in the radial recursion. They change the unweighted estimate by \(O_A(d^{-A})\) at most, by applying the angular expansion to both kernels and using the bounded parameter derivatives of its finite terms in absolute Taylor norm. The diagonal stays fixed. The discrepancy now has the required vanishing derivatives as a function of \(t\).

\hypertarget{sec-why-arbitrarily-high-degrees-are-harmless}{}

\subsection{Why arbitrarily high degrees are harmless}\label{why-arbitrarily-high-degrees-are-harmless}

We include details because a small unweighted error alone does not justify applying (E2). Fix a large absolute \(B\) and split at \(k=d^B\). Below this split the weighted error is \(O_A(d^{26B-A})\). We show that above it the error is \(o(d^{-1})\) for sufficiently large absolute \(B\), independent of \(A\). Take \(A>26B+3\).

Remove the smooth remainder of \(F_d\), already small in weight 320. Call the remaining discrepancy \(Y\). Near one it has a uniformly convergent expansion

\[\adjustbox{max width=\linewidth}{$\displaystyle  Y(t)=t\sum_{j\ge0} c_j(1-t^2)^{j/2},\qquad |c_j|\le C_A^{j+1}.$}\]

This follows from the endpoint argument above and division by \(t\) there. Oddness treats \(-1\). For odd \(j\le240\), \(c_j=0\), since the removed smooth remainder has only even powers through this order. Subtract the terms through \(2d\) globally and call the resulting function \(Y_*\). The even terms are polynomials of degree \(\le 2d+1\). For odd \(j>240\) the weighted tail of each term without \(c_j\) is at most

\[\adjustbox{max width=\linewidth}{$\displaystyle  (Cj)^{Cj} (d^B)^{26-\lfloor j/4\rfloor}.$}\]

Indeed expand \((1-y)^{j/2}\) with \(y=t^2\). Taylor coefficients in absolute value have falling-factorial moment of order \(l=\lfloor j/4\rfloor\) at most \(j^l 2^{j+1}\) by differentiating \(l\) times and splitting the remaining exponent into its integer and fractional parts. The fractional binomial series has norm at most two. Each monomial \(t^{2i+1}\) has harmonic mass one, supported through degree \(2i+1\), and for \(2i+1>d^B\) the falling factorial is at least \((i/2)^l\). This proves the tail estimate. Summing up to \(2d\) costs \(o(d^{-1})\) for large enough absolute \(B\), since the negative exponent grows linearly in \(j\) and \(C_A\) is fixed as \(d\) tends to infinity.

It remains to bound \(Y_*\). For \(r=\lfloor 3d/4\rfloor\) and large \(d\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \max_{0\le l\le r}\|Y_*^{(l)}\|_\infty\le(C_A d)^{C d}, \quad\text{({E4})}$}\]

with an absolute exponent constant \(C\). Near the endpoints, the remaining series starts above \(2d\). On a complex circle of radius a small fixed multiple of \(1-|t|\) its modulus is bounded by \(C_A^{2d+3}(C(1-|t|))^{d+1/2}\), shrinking the endpoint neighborhoods as necessary. Cauchy\textquotesingle s estimates give (E4) there, with derivatives extending to the endpoints.

On a compact real interval away from the endpoints the subtracted terms satisfy (E4) by ordinary Cauchy bounds. For the rounded terms the integrands for \(x<1\) are uniformly bounded and analytic in a complex \(t\) disk of radius \(c_A\sqrt{1-x}\) about each real point of that interval. To verify this, for \(x\) bounded away from one use \(|P|\le Q(\sqrt{t^2+x(1-t^2)})<1\) with a uniform margin. Near \(x=1\) the argument \(P\) of \(h\) converges to \(4t^3-3t\) with analytic error \(O_A(1-x)\) on a fixed complex neighborhood, by using the expansion of \(B\) in \(\sqrt{1-s}=\sqrt{1-x}\sqrt{1-t^2}\) with no linear square-root term. The only interior contacts with \(\pm1\) are at \(t_0=\pm1/2\). On the real interval near each such point,

\[\adjustbox{max width=\linewidth}{$\displaystyle  1-|P|\ge c_A(1-x+(t-t_0)^2).$}\]

Indeed the radial loss is at least \(c_A(1-x)\) by \(Q'(1)>0\). The limiting polynomial has quadratic contact, with perturbation \(O_A(1-x)\), giving the combined estimate by taking a small positive multiple of this second bound and the rest of the first. The first derivative is \(O_A(|t-t_0|+1-x)\) and the second uniformly bounded locally. A sufficiently small multiple of \(\sqrt{1-x}\) for the disk radius thus keeps \(P\) inside the unit disk. For the label factor use \(1-s=(1-x)(1-t^2)\) directly. This proves the analytic bound. The density of \(x\) is proportional to \(x^{-1/2}(1-x)^{(d-4)/2}\). Its moment of \((1-x)^{-r/2}\) is bounded for large \(d\) by the beta integral. Integrating the Cauchy derivative bounds proves (E4).

Apply the spherical Laplacian \(b=\lfloor 3d/8\rfloor\) times. The coefficients after expansion in ordinary derivatives have total polynomial coefficient norm at most \((Cd)^{Cd}\), by differentiating polynomials of degree at most \(2b\) in each step. Thus \(\|\mathcal L^bY_*\|_2\le(C_A d)^{Cd}\). Orthogonality and integration by parts give

\[\adjustbox{max width=\linewidth}{$\displaystyle  |[Y_*]_k|\le \sqrt{N_k}\,(C_A d)^{Cd} k^{-2b},$}\]

where \(N_k\) is the real degree-\(k\) dimension. For \(k>d^B\) we have \(N_k\le(2k)^d\), by counting homogeneous monomials. The weighted sum is \(o(d^{-1})\) once \(B\) is sufficiently large, because \(2b-d/2\ge d/4-2\). All exponents multiplying \(d\) in (E4) and this estimate are absolute. Only the fixed bases of the exponential bounds depend on the finite approximation order. This completes the weighted estimate and hence the even-dimensional proof.

\hypertarget{sec-proof-11}{}

\hypertarget{sec-inverting-the-loss-of-one-coordinate}{}

\section{Inverting the loss of one coordinate}\label{inverting-the-loss-of-one-coordinate}

Take odd \(d\), \(e=d-1\), and use the normalized projection pullback \(\mathcal T\) from dimension \(e\) to \(d\). Its matrix in the real odd harmonics is lower triangular, column stochastic and denoted by \(T_{kl}\). We need an exact inverse with a controlled loss of smoothness. The useful fact is that \textbf{all off-diagonal entries of the inverse are nonpositive}.

\hypertarget{sec-the-transition-probabilities}{}

\subsection{The transition probabilities}\label{the-transition-probabilities}

Write \(k=l+2j\) with \(j\ge0\) and \(\lambda=l+(d-2)/2\). If \(r\) is the last coordinate of a uniform real point, then

\[\adjustbox{max width=\linewidth}{$\displaystyle  \begin{aligned}
 T_{ll}&=\frac{(\mathbb E(1-r^2)^{l/2})^2}{\mathbb E(1-r^2)^l},\\
 \frac{T_{l+2j,l}}{T_{ll}}
 &=\frac{(1/2)_j}{j!}\frac{(\lambda)_j}{(\lambda+1/2)_j}
   \left(\frac{(l/2)_j}{((l+d)/2)_j}\right)^2
   \frac{\lambda+2j}{\lambda}.
 \end{aligned} \quad\text{({E5})}$}\]

Here \((x)_j\) is the rising factorial. To derive this, pull back a unit degree-\(l\) harmonic of the projected direction. Its mass in degree \(k\) is the squared projection of the constant latitude function onto \((1-r^2)^{l/2} C_{2j}^\lambda(r)\), with probability weight proportional to \((1-r^2)^{(d-3)/2}dr\). Indeed after removing the displayed power the orthogonality weight is \((1-r^2)^{\lambda-1/2}\). These products times the direction harmonic are restrictions of polynomials of degree \(l+2j\), orthogonal to lower degrees by first expanding in the direction and then in the latitude. They span the even latitude part by polynomial density. The addition formula then gives the same masses for the rotated kernel.

Relative to order zero, the inner product with the constant is \((\lambda)_j(l/2)_j/(j!((l+d)/2)_j)\). This follows by integrating the terminating series \((-1)^j(\lambda)_j\,{}_2F_1(-j,\lambda+j;1/2;r^2)/j!\) using the beta moments and the terminating Vandermonde identity. The relative squared norm is \((2\lambda)_{2j}\lambda/((2j)!(\lambda+2j))\) by Gegenbauer orthogonality \cite{dlmf}. Taking the squared quotient gives (E5).

\hypertarget{sec-a-monotone-ratio-gives-a-stable-inverse}{}

\subsection{A monotone ratio gives a stable inverse}\label{a-monotone-ratio-gives-a-stable-inverse}

For fixed \(k\) the ratio \(T_{k+2,l}/T_{kl}\) decreases with \(l\le k\). Indeed in (E5) only the following factors in the ratio depend on \(l\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  \frac{j+1/2}{j+1}\frac{\lambda+j}{\lambda+j+1/2},
 \qquad j=(k-l)/2 .$}\]

Differentiate the logarithm in \(l\). The first denominator product \((j+1/2)(j+1)\) is smaller than \((\lambda+j)(\lambda+j+1/2)\), so the negative term dominates.

Put \(U=T^{-1}\) as a formal triangular matrix. For column \(l\) we have \(U_{ll}=1/T_{ll}\) and \(U_{l+2,l}<0\). If all off-diagonal terms through row \(k>l\) are nonpositive, then \(\sum_{i=l}^k T_{ki}U_{il}=0\) on odd indices. Replacing row \(k\) by row \(k+2\) in this partial sum multiplies its sole positive term by the largest ratio. Hence the new sum is nonnegative, which proves \(U_{k+2,l}\le0\). Dropping the negative terms also proves

\[\adjustbox{max width=\linewidth}{$\displaystyle  |U_{kl}|\le T_{kl}/(T_{ll}T_{kk}),\qquad k>l.$}\]

In fact inversion loses only half a power. For \(w_i=(1+i)^p\), \(p\ge0\) fixed, sum the off-diagonal equations of \(TU=I\). Since each column of \(T\) is a probability vector supported at and above its index, the common sign gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \sum_{i>l}w_i|U_{il}|
 \le \sum_{i>l}|U_{il}|\sum_{k\ge i}w_kT_{ki}
 =\sum_{j>0}w_{l+2j}T_{l+2j,l}/T_{ll}.$}\]

In (E5) the first factor is \(O((1+j)^{-1/2})\), the second at most one and the last at most \(1+2j/l\). For fixed integer \(b>p+3\) and \(d\ge2b\), the ratio inside the square is at most \((l/2)_b/(l/2+j)_b\le C_b(1+j/l)^{-b}\). Summing first up to \(l\) and then on dyadic intervals gives \(O_p((1+l)^{p+1/2})\). The same bound includes the diagonal since \(1/T_{ll}=\sum_{j\ge0}T_{l+2j,l}/T_{ll}\). It also bounds the forward weighted column since \(T_{ll}\le1\). Thus both maps take weight \(p+1/2\) to \(p\) uniformly in large dimension. In particular \(Ut\) has any prescribed fixed weight for sufficiently large \(d\). The identity \(\mathcal T h=h\) holds by rotation of a random hyperplane and the formal inverse therefore fixes \(h\) exactly.

\hypertarget{sec-returning-to-the-target}{}

\subsection{Returning to the target}\label{returning-to-the-target}

Use \(F=U H_d\) in dimension \(e\), keeping its scalar multiple of \(h\) exact. Then \(\mathcal T F=H_d\) by the triangular identities and absolute summability. Consequently \(F(1)=1\) and \(D_e(F)=0\) by the first-harmonic projection identity in the normalized projection proof.

For precision about the expansion required in the even case, \(\mathcal T\) on each fixed odd polynomial has its expansion in \textbf{every fixed weight}. Indeed its unweighted expansion through any order was proved in the normalized projection argument. The remainder of a fixed truncation is bounded uniformly in weight \(2p\) by (E5) and the finite polynomial approximation. Interpolation between weights zero and \(2p\) gives an error of order \(d^{-A}\) in weight \(p\) by first truncating through order \(2A-1\) and then discarding the extra polynomial terms. The same expansion can be inverted formally on \(t\) since the leading operation is the identity. Thus a finite polynomial expansion \(G\) satisfies \(\|\mathcal T G-t\|_{d,p}=O_A(d^{-A})\) for any fixed \(p\) at the chosen precision. Taking \(p\) large enough for the inverse estimate gives \(\|G-Ut\|_{e,320}=O_A(d^{-A})\). Reexpand in \(1/e\) and use the gamma ratio for \(\alpha_d\). This proves the even-case hypotheses for \(F\) with the asserted leading term. Its sign law pulls back to an exact sign law for \(H_d\). This completes (E1).

\hypertarget{sec-proof-12}{}

\hypertarget{sec-local-linearity-and-a-quantitative-obstruction-to-finite-attainment}{}

\section{Local linearity and a quantitative obstruction to finite attainment}\label{local-linearity-and-a-quantitative-obstruction-to-finite-attainment}

For all sufficiently large real dimensions \(d\) there is a radius \(\epsilon_d>0\) such that for every continuous odd kernel \(P\) with \(\|P-t\|_{d,p_d}<\epsilon_d\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_d(P)=L_d(P):=\frac{2D_d(P)}{\alpha_d}-P(1).
 \quad\text{({L1})}$}\]

Here \(M_d(P)\) is the least cost of \(P\) applied to inner products of real unit vectors, tested by symmetric forms on a single sign list. We use the notation of the \hyperlink{sec-proof-8}{exact formula}, including \(\|P\|_{d,p}=\sum_k(1+k)^p|[P]_k|\) in normalized real harmonics. Use \(p_d=26\) for even \(d\) and \(p_d=26+1/2\) for odd \(d\). In particular at each such fixed \(d\) one neighborhood works for polynomials of \textbf{arbitrary degree}, with their sizes measured in this norm.

For a given \(P\) write \(u=D_d(P)/\alpha_d\), \(v=u-P(1)\), and put \(F=(u h-P)/v\). Near \(P=t\) both scalars are positive, \(D_d(F)=0\) and \(F(1)=1\). A sign law for \(F\) proves (L1) by the identity \(P=u h-v F\). A small change of \(P\) changes \(F\) by a small multiple of \(h\) and a small odd kernel in weight \(p_d\). In odd dimension first apply the exact projection inverse. It fixes \(h\), sends weight \(p_d\) boundedly into weight 26 and preserves the two constraints by the forward identities.

Only a finite-dimensional perturbation needs the endpoint argument. In even dimension write the smooth change as \(A+R\). Take an odd polynomial \(A\) of degree at most 21 matching its first ten endpoint data (orders zero through nine) and first harmonic. Indeed odd polynomials through degree 19 interpolate these data at one except for the harmonic, since a vanishing jet forces divisibility by \((1-t^2)^{10}\). Add a multiple of \(t(1-t^2)^{10}\) to match the first harmonic, which is nonzero on that polynomial. All these operations are continuous in weight 26 at fixed dimension by Markov\textquotesingle s inequality. The remainder \(R\) satisfies the homogeneous conditions of the interior theorem. Reserve it for the second law.

It remains to check that the even proof is open at its constructed target at fixed dimension. The covariance has a strict coefficient lower bound proportional to \((1+j)^{-5/2}\) and the perturbation of the second law has norm strictly below its allowed radius. Perturb the 240 parameters of the first law to match the changed endpoint coefficients. This is possible continuously by the invertible Jacobian, since the first 120 derivatives of the polynomial \(A\) vary continuously. We also match the change in the multiple of \(h\), which has a convergent expansion in the square root of the distance to \(t=1\) from the left. The adjusted law keeps coefficient positivity and the exact zero first harmonic. After matching, the discrepancy varies continuously in weight 26. Indeed the polynomial part varies in every weight. For the rest the high-degree estimates in the even proof hold locally uniformly: the endpoint odd powers through 240 vanish, the remaining finite endpoint terms have summable weighted tails, and the integrated derivative estimate gives a summable uniform bound at fixed large dimension. Low harmonic coefficients are continuous by integration. Thus the second law still absorbs the discrepancy together with \(R\), since its mixture weight is positive at fixed dimension. This proves (L1).

\hypertarget{sec-what-every-near-maximizer-must-reproduce}{}

\subsection{What every near maximizer must reproduce}\label{what-every-near-maximizer-must-reproduce}

Normalize a finite symmetric matrix \(A\) to have absolute sign optimum one. Orient its sign so its linear score on the chosen unit vectors is nonnegative. Put \(\Lambda(P)=\sum_{i,j}A_{ij}P(\langle x_i,x_j\rangle)\) and \(\Delta=M_d(t)-\Lambda(t)\). Applying (L1) with both signs of any perturbation and taking a limit to the radius gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  |\Lambda(P)-L_d(P)|\le \epsilon_d^{-1}\Delta\|P\|_{d,p_d}
 \quad\text{for every continuous odd }P .
 \quad\text{({L2})}$}\]

For example, on any maximizing sequence at fixed \(d\), the score of \(t^3\) tends to \(6/(\alpha_d(d+2))-1\). In fact convergence to \(L_d(P)\) holds for every continuous odd \(P\) of finite \textbf{unweighted} harmonic norm. Indeed \(|\Lambda(Z_k)|\le\pi-1\) by the unrestricted symmetric bound since each \(Z_k\) is Gram in some dimension. This gives a uniform tail bound, so polynomial approximation in harmonic norm suffices. No bound on the sum of absolute matrix entries is required.

\textbf{Why a finite list cannot attain the constant.} There is also a direct argument without perturbations. Merge identical or antipodal points, absorbing signs into the matrix. This restricts the sign maximum to at most one. On the distinct lines left over, the negative law \(H_d\) of the exact formula gives positive probability to every sign pattern. Indeed in the even construction its first mixture component has a Gaussian covariance with positive weights on arbitrarily high powers \(\Re(z^3)|z|^{2j}\). For generic rotation no two distinct lines lie in a common complex line, so every off-diagonal \(|z|<1\). A sufficiently high such Gram matrix is strictly diagonally dominant, hence the covariance is positive definite. The orthant probabilities are positive. In odd dimension generic normalized projection preserves the distinct lines, and the even proof applies to the inverse target.

Equality would require this negative law to score \(-1\) and the positive hyperplane law to score \(1\). Full support would make the quadratic form equal to \(-1\) on every remaining sign vector, contradicting the second requirement.

\textbf{Quantitative separation.} If \(N\) is the number of distinct absolute inner products, then

\[\adjustbox{max width=\linewidth}{$\displaystyle  \Delta\ge c_d (N+1)^{-(29+2\lceil d/4\rceil)} \qquad (c_d>0). \quad\text{({L3})}$}\]

To see this partition \([1/4,1/2]\) into \(N+1\) equal intervals and pick one whose interior misses the absolute inner products. On its central half place a fixed nonnegative nonzero smooth bump rescaled to that half and extend oddly. Then \(\Lambda(P)=0\) and \(L_d(P)\ge c'_d/(N+1)\) by the positive sphere density.

Put \(r=14+\lceil d/4\rceil\). The \(L^2\) norm of the bump after applying the spherical Laplacian \(r\) times is \(O_d((N+1)^{2r-1/2})\) by scaling and the fixed smooth coefficients. By Cauchy-Schwarz in harmonic coefficients,

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|P\|_{d,p_d}
 \le \|\mathcal L^r P\|_2
 \left(\sum_{k\ge1}
 \frac{(1+k)^{56}N_k}{(k(k+d-2))^{2r}}\right)^{1/2}$}\]

where the dimension \(N_k=O_d(k^{d-2})\). The sum converges since \(4r\ge56+d\). Use (L2) and weaken the resulting exponent by one half to get (L3). This bound is intended to show a polynomial obstruction, with no claim of a sharp rate in \(N\).

\hypertarget{sec-proof-13}{}

\hypertarget{sec-exact-costs-for-arbitrary-fixed-taylor-cutoffs}{}

\section{Exact costs for arbitrary fixed Taylor cutoffs}\label{exact-costs-for-arbitrary-fixed-taylor-cutoffs}

Write \(P_m(t)=\sum_{j=0}^{m-1}\binom{2j}j\,t^{2j+1}/(4^j(2j+1))\) for each integer \(m\ge1\). For all sufficiently large \(d\) depending on \(m\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  M_d(P_m)=\frac{2D_d(P_m)}{\alpha_d}-P_m(1). \quad\text{({L4})}$}\]

Consequently for any fixed \(m\) the same equality holds uniformly on the whole positive cone generated by \(P_1,\ldots,P_m,\arcsin\), by subadditivity and the common linear lower bound. This includes all monotone filters constant from index \(m\) onward. For \(\arcsin\) itself equality follows immediately from the hyperplane law.

We spell out the changes required for \(m>1\). The normalized residual is \(F=(u h-P_m)/(u-P_m(1))\) as above, with \(u=D_d(P_m)/\alpha_d=1/a+O_m(d^{-m})\) by the sphere moments. Its leading function is now

\[\adjustbox{max width=\linewidth}{$\displaystyle  F_*=\frac{\arcsin t-P_m(t)}{\pi/2-P_m(1)} .$}\]

Use \(Q_*=\sin(F_*/a)\) as the initial covariance of the \textbf{first} law. Leave the second law \(J_d\) unchanged, but set its mixture weight to \(\eta=d^{-m-1}\) in the even construction. When starting in odd dimension use the projection inverse on \(F\) first, taking the weight with the resulting even dimension. All orders below are for fixed \(m\).

The derivative factorization gives zero Taylor coefficients below degree \(2m+1\) in \(Q_*\) and coefficients at odd degrees \(N\ge2m+1\) bounded below by \(c_m N^{-5/2}\). The endpoint regularity and positive derivative at one persist by the arcsine expansion. The only new issue is that correcting this series can make the first few Taylor coefficients negative. We will first use the series as a scalar function and then prove that the complex covariance is positive semidefinite on the actual sphere.

\hypertarget{sec-the-angular-estimate-with-signed-low-coefficients}{}

\subsection{The angular estimate with signed low coefficients}\label{the-angular-estimate-with-signed-low-coefficients}

As in the original recursion, every finite correction, including the 240 endpoint parameters, starts at least cubically, vanishes to first order at one, and has coefficient bound \(O_m(N^{-5/2})\) with a constant also depending on the fixed approximation order. For the resulting \(Q\), the high coefficients remain positive and any negative ones have total size \(O(1/d)\) at bounded degrees. Uniformly for large \(d\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  |Q(e^{iv})|^2\le1-c_m\sin^2 v,\qquad
 \sup_{|t|\le1}|Q'(t)|\le C_m. \quad\text{({L5})}$}\]

For the first estimate write \(Q=\sum q_j t^j\) and expand \(1-|Q(e^{iv})|^2=\sum_{i,j}q_i q_j(1-\cos((i-j)v))\). For a negative \(q_i\) at low index and a positive \(q_j\) compare its factor to twice the factor for \((2m+1,j)\) plus twice that for \((i,2m+1)\) by the squared triangle inequality on the circle. The first charge is absorbed by the fixed positive coefficient at \(2m+1\). The second is \(O_m(d^{-1})\sin^2 v\) after summing, absorbed by the pair \(2m+1,2m+3\). The second estimate follows by summability. Thus \(|Q(r)|<1\) for \(0\le r<1\) and all arguments of \(h\) remain admissible even before proving positivity of the covariance.

For every odd \(l\) the absolute Taylor sum of \(Q^l\) is \(O_m(l^{1/4})\). Indeed (L5) gives circle \(L^2\) bounds \(O_m(l^{-1/4})\) for \(Q^l\) and \(O_m(l^{3/4})\) for its derivative. Apply Cauchy-Schwarz to coefficients up to \(l\), then with reciprocal degree weights above \(l\). In the angular expansion of \(h(Q(r)\cos(3\phi))\), powers \(l\) have weights \(O(l^{-3/2})\). Conditional on any radial term of \(Q^l\) the frequency is still three times a fair sign sum of length \(l\), and total degree is at least \(3l\). Thus the same uniform error bound applies with the additional summable majorant \(O_m(l^{-3/2+1/4})\). This proves the required signed version of the angular expansion. Zero first mass follows from the same three-point symmetry without any positivity requirement.

\hypertarget{sec-recover-positivity-on-the-sphere}{}

\subsection{Recover positivity on the sphere}\label{recover-positivity-on-the-sphere}

The radial recursion and endpoint adjustment now apply as scalar constructions, using any sufficiently large fixed approximation order. The high-degree tail estimate can have any specified fixed power saving in weight 26. Increase the split exponent \(B\) in that proof, then take the approximation order above \(26B+m+3\). In particular the error is \(o(\eta)\). The tail estimate requires only the uniform bound on compact subsets of the disk and endpoint regularity, both available here.

Let \(D\) be the working even dimension and \(G\) its target, so \(G=F\) in even dimension and \(G=\mathcal T^{-1}F\) in the odd case. At each odd \(k=2j+1\), \(1\le j<m\),

\[\adjustbox{max width=\linewidth}{$\displaystyle  [G]_k\asymp_m D^{-(m-j)}
 \quad\text{with positive leading coefficient}. \quad\text{({L6})}$}\]

For \(F\) the leading contribution is the first omitted monomial \(t^{2m+1}\). Its normalized harmonic coefficient has this order by counting downward steps in the zonal recurrence. The next tail contributes \(O_m(d^{-(m+1-j)})\) by Cauchy-Schwarz using its pointwise bound \(C_m |t|^{2m+3}\) and the sphere moments. The change of \(u\) contributes only \(O_m(d^{-m})\). The odd projection inverse has diagonal tending to one on each fixed degree, and the lower degrees in its triangular action have smaller order, with zero first coefficient. This proves (L6).

Write \(P(z)=\Re(z^3)B(|z|^2)\) for the constructed scalar function. For independent uniform points write \(z\) for their complex inner product. Let \(p_k\) be the coefficients of \(z^3B(|z|^2)\) in the frequency-three harmonics \(L_k\) of the interior proof. These are also the coefficients of \(\mathcal R P\) in real degree \(k\). For \(k\ge2m+1\) they are nonnegative by the high Taylor coefficients, since lower powers cannot contribute to those degrees. For the few remaining \(k\), projecting the norm estimate on the rounded mixture and using \(|h(P)-aP|\le C|P|^3\) gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  |a p_k-[G]_k|\le
 C_m\big(\eta+ D^{k/2}\|P\|_{L^6}^3\big). \quad\text{({L7})}$}\]

Indeed averaging is contractive in \(L^2\) and coefficient extraction costs \(\sqrt{N_k}=O_k(D^{k/2})\). The second law has nonnegative coefficients of sum one. The scalar first law differs from the bounded-norm target by \(O_m(\eta)\) in harmonic norm by construction.

We claim \(\|P\|_{L^6}=O_m(D^{-m-1/2})\). First it is \(O(D^{-3/2})\) by \(|P(z)|\le C|z|^3\). The Taylor terms of degree at least \(2m+1\) have total \(L^6\) norm \(O_m(D^{-m-1/2})\) by the complex sphere moments. Their projections to the fixed lower degrees obey the same bound. In detail, \(\|L_k\|_{L^6}=O_k(D^{-k/2})\) for fixed \(k\) and coefficient extraction costs \(O_k(D^{k/2})\) in \(L^2\). The norm estimate follows by writing \(L_k\) as \(z^3\) times the normalized radial Jacobi polynomial of degree \(l=(k-3)/2\). Its coefficient at power \(s^i\) is \(O_l(D^{i-l})\) by expanding \(\,{}_2F_1(-l,l+n+2;4;s)\) and dividing by its value at one, where \(n=D/2\). The same estimates apply to real parts.

Thus removing the finitely many lower projections leaves an \(O_m(D^{-m-1/2})\) remainder in \(L^6\), since all lower Taylor monomials lie in those projections. Add the lower projections back using (L6) and (L7). This gives

\[\adjustbox{max width=\linewidth}{$\displaystyle  \|P\|_{L^6}\le C_m(D^{-m-1/2}+\|P\|_{L^6}^3).$}\]

The cubic is absorbed by the preliminary bound. In (L7) both errors are now smaller than (L6), so every remaining \(p_k\) is positive. Consequently the frequency-three series is a unit covariance (the summable Taylor series gives absolute harmonic convergence). The first law is genuine. The unchanged interior argument absorbs the \(o(\eta)\) error. Pulling back if needed proves (L4).

\textbf{Author contributions and AI assistance.} The author directed the research and contributed ideas that shaped the proof strategy. AI assistants contributed to the arguments, checks and exposition. Independent AI readers checked the central arguments. Human mathematical review is pending.

%% file: sections/claim.tex
Let \(A\) be a real symmetric matrix. Compare the largest absolute value of \(\sum A_{ij}\langle x_i,x_j\rangle\) on unit vectors in \(\mathbb R^d\) with the largest absolute value of \(\varepsilon^\top
A\varepsilon\) on signs. We allow any matrix size and any diagonal. Both sides use a single list. The bilinear problem permits two different lists and has a different constant.

%% file: sections/proof.tex
\section{Why the first harmonic matters}\label{sec:1}

\inlineclaim{Example}{obstruction}{The slope and the first harmonic} In dimension three, \(X_1\) is uniform on \([-1,1]\), so \(\alpha_3=3/4\). Subtracting the first spherical harmonic leaves a function with

\[ \text{first harmonic of } H_3=0,\qquad
 H_3'(0)=4(2/\pi-3/4)<0 .\]

The derivative measures the slope at a point. The harmonic coefficient averages over a whole sphere. A construction that requires all Taylor coefficients to be nonnegative would therefore fail even this test. This example illustrates the obstruction. Our exact realization holds for sufficiently large \(d\).